\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
            urlcolor=blue!40!black]{hyperref}
\newcommand{\manuscripttitle}{Strict convexity of planar first-passage shapes for absolutely continuous laws}
\newcommand{\manuscriptkeywords}{first-passage percolation, limit shape, strict convexity, quantile perturbation}
\hypersetup{pdftitle={\manuscripttitle},pdfauthor={Joseph M. Shunia},
 pdfsubject={Distribution transfer of strict convexity in planar first-passage percolation},
 pdfkeywords={\manuscriptkeywords}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\clip}{\operatorname{clip}}
\title{\vspace{-1.5\baselineskip}\manuscripttitle}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States.
 Email: \href{mailto:jshunia@gmail.com}{\texttt{jshunia@gmail.com}}.}}
\date{December 6, 2026}
\begin{document}
\maketitle
\vspace{-\baselineskip}
\begin{abstract}
We extend the strict-convexity argument for planar first-passage percolation
with exponential weights to every absolutely continuous nonnegative
edge-weight law with a finite exponential moment. A bounded density tilt,
coupled through quantiles, lowers weights by a linear amount on a set of
arbitrarily high probability and has quadratic relative entropy. Path
counting makes the resulting savings uniform over all sufficiently long
paths in a finite region. This replaces the exponential scaling in the
positive-defect bound of OpenAI's September 2026 road construction. We
verify the general-law inputs and uniformities needed by its geometric
contraction. The conclusion excludes flat boundary segments without a
smoothness or positivity assumption on the density.
\\[2mm]
\\[2mm]
\end{abstract}

\section{Introduction}

Assign independent travel times, each uniform on $[1,2]$, to the
undirected nearest-neighbor edges of the square lattice. The cost of a
path is the sum of its edge times, and the passage time $T(x,y)$ is the
infimum of the costs of finite paths from $x$ to $y$. The shape theorem
gives a deterministic norm $\mu$ on $\R^2$. Its unit ball describes the
large-scale set reached within a given time. Whether this ball has a
flat side is a question about the optimization over paths, even for this
elementary distribution.

OpenAI's September 2026 manuscript proves strict convexity for
exponential weights and, by a separate argument, differentiability for
all Gamma laws~\cite{openai}. The uniform example lies outside its
strict-convexity theorem. So does the distribution with density one on
$[1,3/2]\cup[3,7/2]$, which illustrates why a change of measure must
allow gaps in the support.

\begin{theorem}\label{thm:main}
Let $\nu$ be a probability measure on $[0,\infty)$, absolutely continuous
with respect to Lebesgue measure, such that
$\int e^{at}\nu(dt)<\infty$ for some $a>0$. Give the undirected
nearest-neighbor edges of $\Z^2$ independent weights with law $\nu$.
If $\mu_\nu$ is the time-constant norm, then
$\mathcal B_\nu=\{x:\mu_\nu(x)\le1\}$ is strictly convex:
its boundary contains no nontrivial line segment.
\end{theorem}

Theorem~\ref{thm:main} answers the question in the ProofAtlas entry on strict convexity. In its December 5, 2026 edition, ProofAtlas ranks the problem 439th of 500 by LLM-assessed mathematical importance. Its original rank was 485~\cite{proofatlas}.

Armstrong and Bou-Rabee state the same conclusion for a broader class of edge laws in their preprint~\cite[Theorem D]{ab}. They require a finite moment of some order greater than one and probability less than one half at the essential infimum. Absolute continuity gives zero mass there, and a finite exponential moment gives all positive moments.
The \href{https://github.com/jshunia/autoresearch/tree/2d6679aa113e960f47013d417273ccdf57b337f4/fpp-absolutely-continuous/lean}{companion Lean formalization} derives Theorem~\ref{thm:main} from their atomless theorem~\cite{lean}.

All constants below may depend on the fixed law $\nu$. We do not assert
uniformity over distributions, differentiability of $\mu_\nu$, or a
quantitative curvature bound.

The proof transfers Part II of~\cite{openai}, rather than deducing the
conclusion from its exponential theorem as stated. The road geometry,
local gauges, tunnel estimates, and contraction are due to that source.
The distribution-specific step is its Proposition 9.5: scaling the
weights in a region of area $O(n^2)$ saves a fixed amount along a path of
length proportional to $n$, with a controlled change in probability law.
We replace that step and check the remaining distribution-dependent
inputs.

The underlying general perturbation principle is already available in
Dembin, Elboim, and Peled~\cite[Lemma 2.12 and Claim 2.14]{dep}.
Their quantile conjugation of Gaussian shifts gives linear displacement
on sets of arbitrarily high probability for every absolutely continuous
law. We give a bounded density tilt as an alternative implementation,
and explain how either version supplies the required positive-defect
bound. The contribution here is the distribution transfer of the
strict-convexity argument, not the general quantile perturbation principle.

\section{A monotone perturbation of an arbitrary density}

Let $F$ be the continuous distribution function of $\nu$, extended by
zero on negative arguments. For $0<\delta\le1/2$, define
\begin{equation}\label{eq:tilt}
 \frac{d\nu_\delta}{d\nu}(t)=1+\delta(1-2F(t)).
\end{equation}
Since $F(X)$ is uniform on $(0,1)$ for $X\sim\nu$, this is a probability
density. Its distribution function is
\begin{equation}\label{eq:cdf}
 F_\delta(t)=F(t)+\delta F(t)(1-F(t)).
\end{equation}
Let $T_\delta(t)=F_\delta^{-1}(F(t))$, using the left quantile for
arguments in $(0,1)$. Values on the irrelevant null set may be assigned
arbitrarily. This map is Borel, $T_\delta(X)\sim\nu_\delta$, and
$T_\delta(t)\le t$ almost surely.

\begin{lemma}\label{lem:tilt}
There are a Borel set $G$ with $\nu(G)\ge1-1/576$ and a constant $g>0$
such that
\begin{equation}\label{eq:drop}
 t-T_\delta(t)\ge g\delta
 \qquad(t\in G,\quad 0<\delta\le1/2).
\end{equation}
Moreover $\KL(\nu_\delta\Vert\nu)\le\delta^2/3$. If $m$ independent
coordinates are transformed and all other independent inputs are
unchanged, their original and transformed joint laws $P,Q$ satisfy
\begin{equation}\label{eq:entropy}
 \KL(Q\Vert P)\le m\delta^2/3,\qquad
 \|Q-P\|_{\TV}\le\delta\sqrt{m/6}.
\end{equation}
\end{lemma}

\begin{proof}
For a density $f$ of $\nu$, put
\[
 M^-f(t)=\sup_{h>0}\frac{F(t)-F(t-h)}h.
\]
This is finite wherever the left derivative of $F$ is finite:
small-$h$ quotients are bounded by differentiability, and for
$h\ge h_0>0$ they are at most $1/h_0$. Lebesgue differentiation and
absolute continuity therefore imply finiteness $\nu$-almost everywhere.
Continuity permits a supremum over positive rational $h$, proving
measurability.

Choose $\eta\in(0,1/4)$ small and $M>0$ large so that
\[
 G=\{t:\eta\le F(t)\le1-\eta,\ M^-f(t)\le M\}
\]
has measure at least $1-1/576$. The quantile restriction loses $2\eta$
of the probability, and $\nu(M^-f>M)\to0$.
For $t\in G$, put $p=F(t)$ and $q=F(T_\delta(t))$.
Continuity and~\eqref{eq:cdf} give $p=q+\delta q(1-q)$.
Hence $q\le p$, $q\ge p/(1+\delta)\ge\eta/2$, and $1-q\ge\eta$.
Consequently
\[
 \delta\eta^2/2\le p-q\le M(t-T_\delta(t)).
\]
Take $g=\eta^2/(2M)$. Neither a positive lower bound on $f$ nor a
connected support was used.

For the entropy estimate set $H=1-2F(X)$, so
$\E H=0$, $\E H^2=1/3$, and $|H|\le1$.
The function $\psi(u)=(1+u)\log(1+u)-u$ has
$\psi(0)=\psi'(0)=0$ and $\psi''(u)\le2$ on $[-1/2,1/2]$.
Thus
\[
 \KL(\nu_\delta\Vert\nu)=\E\psi(\delta H)
 \le\delta^2\E H^2=\delta^2/3.
\]
Product additivity and Pinsker's inequality prove~\eqref{eq:entropy}.
An untouched independent product contributes zero relative entropy,
including when it comprises infinitely many private inputs.
\end{proof}

For the uniform law on $[1,2]$, $\delta=1/10$ and $t=3/2$ give
\[
 T_\delta(3/2)=\frac{13-\sqrt{101}}2
 \simeq1.47506219.
\]
The saving is $(\sqrt{101}-10)/2\simeq0.02493781$.
For a general law the uniform lower bound is on $G$, not on its
entire support.

There is also a direct check using~\cite{dep}.
Write $X=h(Z)$ for the increasing quantile map from a standard
Gaussian $Z$ to $\nu$. Their Claim 2.14 gives, on a set of arbitrarily
high probability, a uniform bound
$h(Z)-h(Z-\delta)\ge c\delta$ for $0\le\delta\le1$.
The Gaussian shift has relative entropy $\delta^2/2$ per coordinate;
measurable pushforward cannot increase it. This gives the same
properties needed below with different constants.

\begin{lemma}\label{lem:paths}
For a finite vertex set $V\subset\Z^2$ and an integer $R\ge1$, except
on an event of probability at most
\begin{equation}\label{eq:paths}
 \frac{16}{9}|V|4^{-R},
\end{equation}
every self-avoiding path starting in $V$ with at least $R$ edges has
at least half its edges weighted in $G$. If all its edges are
transformed, its total saving is at least $g\delta R/2$.
\end{lemma}

\begin{proof}
There are at most $4\cdot3^{m-1}$ self-avoiding paths of length $m$
from a fixed vertex. For a fixed path, independence and a union bound
over subsets give probability at most
$2^m(1/576)^{m/2}$ that at least half its edges are outside $G$.
The product is at most $(4/3)4^{-m}$. Sum over $m\ge R$ and over $V$.
Equation~\eqref{eq:drop} gives the saving, since all other drops are
nonnegative.
\end{proof}

The event in this lemma is uniform over paths chosen after the whole
environment has been observed. Deleting loops is harmless: the saving
on an old walk is at least the saving on its loop erasure, with edge
occurrences counted.

\section{A positive lower bound for road defects}

Assume that $\mathcal B_\nu$ has a nontrivial maximal face, with
extreme endpoints $a,b$ and supporting functional $\ell$ equal to one
there. Damron and Hanson~\cite[Section 3, Propositions 3.2, 3.4 and
Theorem 3.5]{dh} construct a stationary additive cocycle $\mathcal C$
with
\[
 |\mathcal C(x,y)|\le T(x,y),\qquad \E\mathcal C(0,x)=\ell(x).
\]
The construction allows a prescribed supporting functional and
requires no differentiability. Its moment and subcritical-zero-mass
assumptions hold here. Conditioning on the full edge environment
preserves additivity, domination and the mean, and gives an
edge-measurable translation-covariant version. Countability of vertices
and translations allows a common exceptional null set.

We use the road class of~\cite[Definition 9.1]{openai}.
At scale $n$, positions are in $G_n=n^{-1}\Z^2$, while edge costs
remain in their original units. Choose rational $v,w$ near $a,b$
inside the face cone and a positive rational $s<1/4$, and put
\[
 A=v+sw,\qquad B=w+sv,\qquad r=s/1000,\qquad
 \|x\|_*=\|[v\ w]^{-1}x\|_\infty .
\]
An admissible $d$-road, $d\in\{A,B\}$, is a stationary two-sided
locally finite walk with nondecreasing nominal parameter, tracking
within $r$ of the line $td$. Its restriction to a parameter interval
depends on inputs within distance ten of that nominal interval.
The inputs include independent private product variables, and the
period costs are integrable. All fixed rational meshes are made
lattice translations by restricting $n$ to sufficiently divisible
integers.

With $\mathcal C_n(x,y)=\mathcal C(nx,ny)$, define
\[
 D(\gamma)=\tau(\gamma)-\mathcal C_n(x,y)\ge0,\qquad
 Q_n(\gamma)=\tau(\gamma)-n\ell(y-x)
\]
for a path from $x$ to $y$. Defect is additive and nonnegative on
forward subpaths. The random-cut identity
of~\cite[Lemma 9.2]{openai} equates expected period defect with
expected period excess $Q_n$. It uses stationarity and integrability.
Let $b(n)$ be the infimum over admissible pairs of the larger of
their two expected period defects.

\begin{proposition}\label{prop:positive}
There is $c_0>0$ such that $b(n)\ge c_0$ for all sufficiently large
admissible $n$. The constants are uniform over road rules, sufficiently
small $s$, and directions in fixed neighborhoods of the face endpoints.
\end{proposition}

\begin{proof}
Use the four-road square of~\cite[Proposition 9.5, pp.~33--35]{openai}.
Its side length is $L=200$ in $(A,B)$ coordinates. The bottom--right
route $R_1$ and left--top route $R_2$ have the same locally chosen
endpoints. For a common period bound $\beta$,
\begin{equation}\label{eq:routes}
 \E D(R_j)\le C_R\beta\quad(j=1,2),\qquad
 |\tau(R_1)-\tau(R_2)|\le D(R_1)+D(R_2),
\end{equation}
where $C_R=2(L+2)$.

The parallelogram $S$ centered at $(L/2)A$ with coordinate
half-widths two contains a central portion of $R_1$.
The entire input support of $R_2$, including its endpoints, lies
outside $S$. This follows from the radius-ten locality bound and
the separation from the top and left sides of the square.
There are at most $C_V n^2$ vertices in $S$ and $C_E n^2$ edges
with both endpoints in $S$.
Discarding at most two partial edges from the central portion leaves
endpoints separated by at least one in these coordinates.
A microscopic edge has length at most $2K_{\rm lat}/n$.
Thus its loop erasure contains at least
$R=\lfloor n/(2K_{\rm lat})\rfloor$ edges, all in $S$.
These geometric constants are uniform in the stated neighborhoods.

Transform just the edges with both endpoints in $S$ using
$T_\delta$, with $\delta=\varepsilon/n$, leaving private inputs fixed.
For large $n$, $R\ge n/(4K_{\rm lat})$.
Lemma~\ref{lem:paths} shows that, except on an event of probability
$q_n\le Cn^2e^{-cn}$, the old $R_1$ saves at least
\begin{equation}\label{eq:saving}
 \kappa\varepsilon,\qquad \kappa=g/(8K_{\rm lat})>0.
\end{equation}
No other cost increases. The route $R_2$ and its endpoints are
unchanged even when its rule is recomputed.
For the original and transformed joint laws $P,Q$,
Lemma~\ref{lem:tilt} gives
\[
 \|Q-P\|_{\TV}\le C_{\TV}\varepsilon,\qquad
 C_{\TV}=\sqrt{C_E/6}.
\]

Set $\lambda=\kappa\varepsilon/2$, and let $E$ be the event that
the current $R_2$ exceeds the current passage time between its
endpoints by at least $\lambda$.
When~\eqref{eq:saving} holds and the old
$D(R_1)+D(R_2)\le\lambda$, the old $R_1$ is a physical competitor
cheaper than $R_2$ by at least $\lambda$ after perturbation.
Markov's inequality and~\eqref{eq:routes} give
\[
 Q(E)\ge1-q_n-\frac{2C_R\beta}{\lambda},\qquad
 P(E)\ge1-q_n-C_{\TV}\varepsilon-\frac{2C_R\beta}{\lambda}.
\]
Under $P$, domination gives $D(R_2)\ge\lambda$ on $E$, whence
\[
 3C_R\beta\ge\lambda(1-q_n-C_{\TV}\varepsilon).
\]
Fix $0<\varepsilon\le1/2$ with $C_{\TV}\varepsilon\le1/4$ and then
take $n$ large enough that $q_n\le1/4$.
It follows that $\beta\ge\kappa\varepsilon/(12C_R)$.
Taking the infimum proves the assertion.
\end{proof}

This argument uses the old $R_1$ as a competitor; its recomputed
version is irrelevant. It never compares calibrations under different
laws and never assumes a selected path is independent of its weights.

\section{General-law inputs to the contraction}

We verify the remaining distribution-dependent inputs of Part II
of~\cite{openai}. The law $\nu$ remains fixed throughout.

\subsection{Passage-time and path-length estimates}

Damron and Kubota~\cite[Proposition 1.1]{dk} give
\[
 0\le \E T(0,x)-\mu_\nu(x)
 \le C\sqrt{|x|_1\log(2+|x|_1)}.
\]
Damron, Hanson, and Sosoe~\cite[Theorem 1.1]{dhs} give two-sided
exponential concentration at the stronger scale
$\sqrt{|x|_1/\log|x|_1}$ for $|x|_1>1$.
Their assumptions are a positive exponential moment and
$\nu(\{0\})<p_c$, both satisfied here.
Bounded lattice distances are handled by a fixed coordinate path.
Union bounds give the estimates for polynomially many pairs used
in~\cite[Lemma 8.1]{openai}. Exponential moments also bound the
expected maximum of polynomially many edge weights by $O(\log n)$.
Attaching at most two partial edges therefore supplies the same
metric-graph endpoint estimates.

Since $\tau>0$ almost surely, choose $\lambda_0$ with
$3\E e^{-\lambda_0\tau}\le1/2$. The simple-path count gives
\[
 \PP(\text{a path from }V\text{ has at least }R\text{ edges
 and cost at most }t)
 \le \frac83 |V|e^{\lambda_0t}2^{-R}.
\]
Here and below this event refers to self-avoiding paths.
A coordinate path of $\ell_1$-length $m$ has exponential moment
$(\E e^{\theta\tau})^m$ for some $\theta>0$.
Taking $t=cR$ with $c>0$ small and then $R\ge Cm$ gives the
exponential geodesic-length and escape bounds required by
\cite[Lemma 9.3]{openai}. The same count proves existence of finite
geodesics; absolute continuity gives uniqueness.

The restricted-geodesic concatenation
of~\cite[Proposition 9.4]{openai} now applies. Its inputs are precisely
these escape bounds, the mean metric estimate, and a coordinate-path
second moment. Changing their constants changes the fixed anchor mesh
and the lower threshold for $n$, and gives
\begin{equation}\label{eq:upper}
 b(n)\le C_s\sqrt n\log(2+n)\le C'_s n^{3/4}
\end{equation}
for sufficiently large admissible $n$.

\subsection{Local potentials and selected crossings}

We describe the interfaces of the geometric argument to make the
distribution transfer explicit. For any input road pair with period
bound $\beta$, planar intersections supply local approximations, with
$L^1$ error $C\beta$, to centered calibration increments.
Lemma 10.2 of~\cite{openai} is formulated for arbitrary independent
coarse-cell variables. Finite conditional-expectation projections and
an exterior detour give local endpoint potentials, or gauges.
Their support radius depends on the original locality radius and a
fixed coordinate comparison, not on the density.

Lemmas 10.4--10.6 of~\cite{openai} give corrected-cost envelopes of
mean $C\beta$, gauge envelopes of mean $C_s n^{\alpha'}$ for fixed
$3/4<\alpha'<1$, and compatible gauges for a baseline in several
independent exterior completions. The metric lower deficits and
maximum-edge bound just verified are the extra probabilistic input to
the gauge-envelope estimate. Finite averaging over mesh offsets
preserves the estimates and support radius. The independent finite
wall phases give column independence; fixed phase templates on sparse
grids supply the independent fields needed for selected-path bounds.

Sections 12--14 of~\cite{openai} then give estimates for the minimum
corrected cost $X$ of a local crossing between successive $B$-walls
in a narrow horizontal band. The negative first moment satisfies
$\E(X/\beta)^-\le C$. For every fixed upper cap $K$ and tolerance
$\eta>0$, a finite lower cap $J$ gives
\[
 \E\max(-J,\min(X/\beta,K))\le\eta.
\]
There is also a matched-cap conclusion. Given $M_0$ and a finite
list of local nonnegative variables with uniformly bounded first
moments, a fixed finite dyadic menu contains a deterministic
$M\ge M_0$ such that
\begin{equation}\label{eq:caps}
 \E\clip_M(X/\beta)\le\eta,\qquad
 M\sum_i\PP(U_i>M)\le\eta,
 \quad \clip_M(z)=\max(-M,\min(z,M)).
\end{equation}
These conclusions are uniform over input rules with
$c_0\le\beta\le2C_s n^{3/4}$.

For completeness, the probabilistic dependencies of these conclusions
are as follows. Disjoint candidate supports give selected-cut
envelopes with arbitrarily high fixed polynomial tails.
Conditional access charges and forward corridors avoiding all observed
halos give the finite-volume collection bound for tunnel savings.
The bounded-displacement lattice matching of Lemma 12.4 transports
an iid field by an area-preserving deformation. The weak second-moment
bound, collision pruning and one transported chain control selected
tails in a thin diagram. Finally, a long geodesic toward an extreme
endpoint of the face, together with the metric bounds above, supplies
many crossings in slowly varying rows. Bounded row concentration and
the finite dyadic truncation argument give~\eqref{eq:caps}.
These are the steps in Lemmas 12.1--12.9, Proposition 13.5 and
Propositions 14.3--14.5 of~\cite{openai}. They use independence,
first-moment bounds, planarity, and norm geometry. No exponential
density identity enters. In particular the argument does not assume
a finite second moment for tunnel savings or uniform integrability
of the positive link tails.

\section{Preserving locality and excluding flat faces}

\begin{proposition}\label{prop:contract}
For the fixed law $\nu$ and a hypothetical flat face, there are
rational directions $v,w$, a positive rational $s$, an integer $D$,
and $\rho<1$ such that
\[
 b(Dn)\le\rho b(n)
\]
for every sufficiently large admissible $n$.
\end{proposition}

\begin{proof}
We transfer~\cite[Section 15, Proposition 15.2]{openai}, using the
inputs verified above. Compare each horizontal crossing with a
baseline piece having the same endpoints. The short signed wall
adjustments have mean absolute cost at most $C_1s\beta$.
Keep the cheaper physical path. Its normalized corrected cost $Z$
has $\E|Z|\le C_0$. Applying~\eqref{eq:caps} with the additional
variable $Z^+$ gives
\begin{equation}\label{eq:primary}
 \E\clip_M(Z)\le C_1s+\eta,\qquad M\PP(Z>M)\le\eta.
\end{equation}

Use actual $\nu$-weights in disjoint primary and spare tubes, and fresh
independent $\nu$-weights for private exterior completions.
The common-baseline gauge argument applies: every completed world
has the same product marginal, and the baseline retains its own tube
weights and private inputs. The entire primary field is independent
of the spare baseline. The reference to an iid exponential complement
in~\cite[Section 15.2]{openai} is replaced by an iid $\nu$ complement;
all the independence and marginal-law assertions are preserved.

Fixed-length forward transitions to the spare road have fixed support.
Asymmetric clipping and the negative first moment give a finite
cost cap $K_\delta$ for which a transition fails its local test with
probability at most $\delta$. Apply the stationary finite-range
replacement lemma~\cite[Lemma 15.1]{openai} to short clusters of
flags $\{Z>M\}$. Its mean output charge is at most
\begin{align}
 \E\clip_M(Z)+H_*Mp
 +C_0\{2G_*p+2(L_*+1)\delta\}
 +(H_*C_V+2K_\delta)p,\qquad p=\PP(Z>M).                 \label{eq:replace}
\end{align}
This lemma is a statement about stationary local fields and their
independence at a fixed separation. It uses only first moments.
In particular, the success test may depend on the spare cost: its
indicator is bounded by the event of a nearby primary flag before
independence is applied.

The physical parameterization and endpoint accounting in Section 15.6
of~\cite{openai} turn these charges into actual mean excess per old
slot. They give tracking error $C_{\rm tr}s$ and input radius
$R_{\rm out}$, with $C_{\rm tr},R_{\rm out},C_1$ independent of
small $s$, the numerical caps, $\delta$, the input rule and $n$.
All traversed edges lie in preserved tubes. No clipped cost is
substituted for a physical traversal.

Choose an integer
\[
 D\ge\max(1000C_{\rm tr},R_{\rm out}/10,1).
\]
Then choose rational $s>0$ and $\varepsilon>0$ with
$DC_1s<1/4$ and $D\varepsilon<1/4$.
Choose $\delta$ to make the term proportional to $\delta$
in~\eqref{eq:replace} at most $\varepsilon/3$, and obtain $K_\delta$.
Choose $M_0$ large enough that $p\le C_0/M_0$ makes the remaining
terms proportional to $p$ at most $\varepsilon/3$.
Finally choose $\eta$ so the terms controlled by~\eqref{eq:primary}
and $Mp\le\eta$ are at most $\varepsilon/3$.
Choose the finite matched-cap menu, then fix the geometric tolerances
and rational directions for that menu. All choices precede $n$.
The resulting actual mean excess per old slot is at most
$(C_1s+\varepsilon)\beta$.

Group $D$ old slots into one new period and use spatial scale $Dn$.
Costs remain unchanged, tracking is at most $s/1000$, and locality
is at most ten. The private product inputs and their translation
action reindex under this integer rescaling. Construct the other
road in the same way. The common period bound is at most
$D(C_1s+\varepsilon)\beta$, where
$\rho=D(C_1s+\varepsilon)<1/2$.

By~\eqref{eq:upper}, choose pairs with
$\beta\le b(n)+t\le2C_s n^{3/4}$ and let $t\downarrow0$.
The thresholds for $n$ are uniform over these pairs, so the
infimum need not be attained. The fixed integer $D$ preserves all
final mesh divisibility conditions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If a nontrivial flat face existed, Propositions~\ref{prop:positive}
and~\ref{prop:contract} would give, for an admissible $n_0$ above
their thresholds,
\[
 0<c_0\le b(D^kn_0)\le\rho^k b(n_0)\qquad(k\ge0).
\]
Letting $k\to\infty$ is a contradiction.
Every nontrivial boundary segment of a convex norm ball lies in a
supporting face. Thus the absence of such faces is exactly strict
convexity.
\end{proof}

The perturbation and positive-defect estimate themselves require no
tail assumption. In this proof the exponential moment supplies the
metric, maximum-edge and escape estimates in growing polynomial
boxes. Weakening that assumption requires a new uniform treatment of
those estimates; it is not a consequence of the change-of-law lemma
alone.

\section*{AI Assistance Disclosure}

OpenAI's GPT-6.2 Astra was used in an autoresearch loop and reported this discovery to the author.

\end{document}